\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amssymb}
\usepackage{microtype}
\usepackage[margin=1.15in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\w}[1]{\mathtt{#1}}
\newcommand{\dn}{\mathsf{d}}
\newcommand{\sm}{\mathsf{s}}
\newcommand{\rr}{\mathsf{r}}
\newcommand{\el}{\mathsf{l}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\zero}{\mathbf{0}}

\title[The beginning of the Kolakoski sequence]{The beginning of the Kolakoski sequence:\\ unavoidable, but slow to return}
\author{Johnny Paglino}

\date{January 2027}

\begin{document}

\begin{abstract}
The Kolakoski sequence $K=\w{1221121221}\ldots$ equals the sequence of its own run lengths. A word is smooth
if it is a factor of a two-sided sequence over $\{1,2\}$ whose run lengths can be taken for ever without leaving $\{1,2\}$.
We prove two facts about the beginning of $K$, both with computer assistance. (1)~Every smooth word of at
least $10^{40}$ letters contains the first $1{,}153$ letters of $K$. So these letters return in $K$ with bounded gaps.
(2)~For $n>8{,}622{,}646$ the first $n$ letters of $K$ do not occur again before position
$10{,}811{,}872{,}312\,n$, if they occur again at all. Both rest on one description: $K$ begins again exactly where a list of
parities starts with many ones. Fifteen ones can be forced everywhere; thirty-seven do not
occur early. Whether all beginnings of $K$ are forced, and whether they all return, stays open.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The question}
The Kolakoski sequence
\[
  K=K_0K_1K_2\ldots=\w{1221121221221121122}\ldots
\]
is the sequence over $\{1,2\}$ that starts with $1$ and equals the sequence of its own run
lengths~\cite{Kolakoski,Oldenburger}. A \emph{run} is a maximal block of equal letters. It is not known whether $K$ is
\emph{recurrent}, that is, whether every factor of $K$ occurs in $K$ again. Every factor lies in a
beginning of $K$. So the question is whether every beginning of $K$ occurs a second time.

A two-sided sequence $x\in\{1,2\}^{\Z}$ is \emph{smooth} if all its runs have length $1$ or $2$, the same holds for the
sequence $\Delta x$ of its run lengths, and so on for ever. Let $X$ be the set of smooth sequences. A finite word is
\emph{smooth} if it is a factor of some $x\in X$. All factors of $K$ are smooth (Section~\ref{sec:cuts}). Dekking
conjectured the converse, that every smooth word occurs in $K$, and also that $X$ is \emph{minimal}: every smooth word
occurs in every $x\in X$~\cite{Dekking,MWW1}. Both conjectures are open.

The beginnings of $K$ are a natural test for all of these questions, for the following reason.

\begin{proposition}\label{prop:minimal}
$X$ is minimal if and only if every beginning of $K$ occurs in every $x\in X$.
\end{proposition}

So one may take the beginnings of $K$, one after the other, and ask two things. Is this word forced in all
long smooth words? And when does it come back in $K$ itself?

\subsection{Results}

\begin{theorem}[computer-assisted]\label{thm:forced}
Every smooth word of at least $10^{40}$ letters contains the first $1{,}153$ letters of $K$.
\end{theorem}

In particular every block of $10^{40}$ successive letters of $K$ contains these $1{,}153$ letters. The set $X$ is closed under
reversal and under the exchange of $1$ and $2$. So the theorem also holds for the reversed word, for the
exchanged word, and for the word with both changes. The number $10^{40}$ comes from a crude count and is surely far too
large. It cannot be replaced by a number below $24{,}075{,}004$, see Section~\ref{sec:first}.

For the second result let $R(n)$ be the least $a\ge1$ with $K_{a}K_{a+1}\cdots K_{a+n-1}=K_0K_1\cdots K_{n-1}$, and $R(n)=\infty$ if there is none. A
beginning of $K$ of length $b$ is called \emph{$k$-regular} if the numbers $b,P(b),P(P(b)),\ldots,P^k(b)$ are
even, where
\[
  P(n)=K_0+K_1+\dots+K_{n-1},\qquad P(0)=0,
\]
and \emph{$\infty$-regular} if this holds for every $k$. These are notions of Della Corte~\cite[Definition~3]{DC}, for beginnings. He proved that $K$ is
recurrent if and only if it has a nonempty $k$-regular beginning for every $k$ \cite[Lemma~8]{DC}, and conjectured that none is
$\infty$-regular.

\begin{theorem}[computer-assisted]\label{thm:late}
\begin{itemize}
\item[\textup{(a)}] $R(n)>125{,}179{,}746\,n$ for every $n>99{,}667$.
\item[\textup{(b)}] $R(n)>10{,}811{,}872{,}312\,n$ for every $n>8{,}622{,}646$.
\item[\textup{(c)}] The shortest nonempty $35$-regular beginning of $K$ has length $79{,}161{,}021{,}730$. No nonempty beginning of
length at most $99{,}012{,}092{,}369$ is $\infty$-regular.
\end{itemize}
\end{theorem}

So a second copy of the first ten million letters of $K$ starts later than at position $10^{17}$, if there is one. In fact there is one: the
scan behind (c) also shows that the first $43{,}651{,}590$ letters of $K$ occur again (Corollary~\ref{cor:again}).

Theorem~\ref{thm:late} has a consequence for the structure of $K$. Call $K$ \emph{linearly recurrent} with constant $L$ if
every factor $u$ of $K$ occurs in every block of $L|u|$ letters of $K$. Cassaigne and Henry proved that $K$ is linearly
recurrent if it is uniformly recurrent and some smooth word does not occur in it \cite[Theorem~1.40]{CH}.

\begin{corollary}\label{cor:linear}
If $K$ is linearly recurrent with an integer constant $L$, then $L\ge10{,}811{,}872{,}313$.
\end{corollary}

\subsection{One description for both}
The two theorems seem to pull in different directions. They come from the same fact. Given a place $n$ in $K$, write down
the parities of $n,P(n),P(P(n)),\ldots$ Proposition~\ref{prop:dict} says: the
places where a long beginning of $K$ occurs again are the images of the places whose list starts with many ones, and the number of
ones gives the length of the beginning. In an arbitrary smooth sequence there are similar lists. Theorem~\ref{thm:forced} holds because, from every place, a fixed
number of simple moves leads to a place with fifteen ones, whatever the list was at the start. This is a finite
statement about strings of digits. Theorem~\ref{thm:late} holds because a scan of $K$ shows that places with many
ones are rare at the start, and each further $1$ moves the copy away by a factor of about $3/2$.

\subsection{What this does not give}
A finite number of computations of this kind proves nothing for all beginnings of $K$. Theorem~\ref{thm:forced} does not show that $X$ is minimal
or that every smooth word occurs in $K$. Theorem~\ref{thm:late} neither proves nor disproves that $K$ is recurrent: $R(n)$ could be infinite for some $n$. Nothing
here concerns the frequencies of the letters in $K$.

\subsection{Earlier work}\label{sec:earlier}
\emph{Words that must return.} Sing~\cite[p.~6]{Sing} found by computation that every smooth word of at most $11$ letters returns with bounded
gaps in long smooth words, and gave the largest gaps. An earlier note of ours has all words of at most $38$
letters~\cite{WF}. Theorem~\ref{thm:forced} concerns a few special words only, but much longer ones. Cassaigne and Henry conjecture that over an alphabet
of one even and one odd number every smooth sequence contains every smooth word \cite[Conjecture~1.16]{CH}. This is false
over $\{1,8n\}$ \cite{MWW2,Mixed} and open over $\{1,2\}$. If both numbers are even or both are odd, every smooth sequence is uniformly recurrent
\cite[Theorem~8.1.5]{Henry}; see also \cite{CH2}, and \cite{JMPR} for $\{1,3\}$.

\emph{Repetitions.} Carpi~\cite{Carpi1,Carpi2} and Lepist\"o~\cite{Lepisto} found all squares in $K$; there are finitely many, and no cubes.
Carpi~\cite{Carpi2} also proved that for each $k$ only finitely many smooth words have the form $uzu$ with $1\le|z|\le k$. Carpi and
D'Alonzo~\cite{CD} studied the least distance between two copies of one word of length $n$. For smooth words they proved
that it is at least a linear function of $n$, for large $n$. (We have not seen \cite{CD} and quote it from
\cite[Sections~1 and~6]{FF}.) So a bound $R(n)\ge cn$ with some $c>0$ is known, and in a stronger form, for all smooth words in place of the beginnings of $K$. What
Theorem~\ref{thm:late} adds is the size of the constant, for beginnings. In the other direction, F\'edou and
Fici proved that for every smooth $u$ there is a smooth word $uzu$ of length at most $C|u|^{2.72}$ \cite[Theorem~6.2]{FF}. This word need not occur in $K$.

\emph{First returns.} The values $R(n)+1$ for $n\le10{,}000$ are in the OEIS~\cite{OEIS}, without a formula. Della
Corte~\cite{DC} connected returns with $k$-regular beginnings, as said above; he found that the shortest $10$-regular one has
length $6410$. He also gave a construction of arbitrarily long factors of $K$ that occur infinitely often \cite[Section~5]{DC}. Our
Proposition~\ref{prop:dict} is an exact form, for first and for all returns, of the idea in his proof of Lemma~8.

\emph{Columns.} The lists of parities are Della Corte's histories of parity \cite[Definition~7]{DC} and the strings of
Shen~\cite{Shen}. The groups generated by the crossing maps $g_1$ and $g_2$ of Section~\ref{sec:cuts} on strings of a given length were studied by MacAulay~\cite{MacAulay}.

\emph{The space $X$.} Mitchell, Walton and Whittaker proved that $X$ is chain mixing and has no nontrivial finite
factor~\cite{MWW1}. In a preprint of 30 December 2026~\cite{MWW2} they treat the alphabets $\{1,8n\}$, where the space is not minimal and has
infinitely many minimal subsystems. Their general Propositions~2.4 and~2.8 also hold for $\{1,2\}$, and we use them for
Proposition~\ref{prop:minimal}. An expansion with prescribed first letters, which we use throughout, is their staggered
substitution. Their coding of $X$ by infinite paths, on which the shift acts letter by letter, is close to our phases and crossing maps. We have nothing like their results on chain mixing and finite factors. They do not treat the beginnings of $K$ or their
return times. Proposition~\ref{prop:minimal} was in our public note~\cite{PC} on 23 December 2026, with another proof, and
Theorem~\ref{thm:forced} without the number $10^{40}$ in~\cite{P1153} on 26 December. We assume that the two lines of work are independent.

To our knowledge Theorems~\ref{thm:forced} and~\ref{thm:late} are not in the literature, apart from the public notes on which this paper rests (Section~\ref{sec:avail}).

\section{Cuts, phases and moves}\label{sec:cuts}

\subsection{Cuts of \texorpdfstring{$K$}{K}}
The \emph{cut} $n\ge0$ of $K$ is the place before the letter $K_n$. Number the runs of $K$ from $0$. Run $n$ has length $K_n$, so it
starts at the cut $P(n)$. It consists of letters $1$ if $n$ is even, and of letters $2$ if $n$ is odd. The \emph{column} of the
cut $n$ is the infinite string of digits
\[
  v(n)=\bigl(n,\;P(n),\;P^2(n),\;P^3(n),\ldots\bigr)\bmod 2 .
\]
For example $v(0)=000\ldots$ and $v(1)=111\ldots$, because $P(0)=0$ and $P(1)=1$. A beginning of length $b$ is $k$-regular if and only if $v(b)$ starts with $k+1$ zeros.

$K$ contains no $\w{111}$ and no $\w{222}$, since its run lengths are $1$ and $2$. So among any three successive letters there are a $1$
and a $2$. In particular $P$ is strictly increasing, and it increases by at least $4$ over three steps.

\subsection{Smooth words}
We need the same lists of digits for finite words. Let $W$ be a smooth word, a factor of $x\in X$. Let $W'$ be the word of the lengths of
the runs of $W$, where the first and the last run of $W$ are left out. The runs that are kept are complete runs of $x$. So $W'$ is
a factor of $\Delta x$, and it is smooth. Put $W^{(0)}=W$ and $W^{(i+1)}=(W^{(i)})'$.

\begin{lemma}\label{lem:length}
$|W|+7\le\frac53\,(|W'|+7)$ for every smooth word $W$.
\end{lemma}
\begin{proof}
Let $m=|W'|$. As $W'$ has no $\w{222}$, at most $(2m+2)/3$ of its letters are $2$. So the sum of its letters is at most $(5m+2)/3$. The two runs left out
have at most $4$ letters. So $|W|\le(5m+14)/3$.
\end{proof}

An \emph{inner cut} of a word is a place between two of its letters. Let $q$ be an inner cut of $W'$. The letter after $q$ is the length of a run
of $W$. Let $\dn(q)$ be the cut of $W$ at the start of this run. At least two letters of $W$ stand before $\dn(q)$: one
in the run whose length is the letter before $q$, and one in the first run of $W$. In the same way at least two letters stand
after it. Hence
\begin{equation}\label{eq:inner}
  \dn(q)-1,\quad \dn(q),\quad \dn(q)+1\quad\text{are inner cuts of }W .
\end{equation}

The \emph{phase} of an inner cut $q$ of $W^{(i)}$ is a string of $i$ digits. For $i=0$ it is empty. For $i\ge1$ its first
digit is $0$ if the letter of $W^{(i-1)}$ after $\dn(q)$ is $1$, and $1$ if this letter is $2$; the other digits are the phase of $\dn(q)$.

\subsection{Crossing a letter}
For $a\in\{1,2\}$ define $g_a$ on finite or infinite strings of digits by $g_a(\text{empty})=\text{empty}$ and
\begin{equation}\label{eq:g}
  g_a(bu)=(1-b)\;g_{1+b}^{\,a}(u)\qquad(b\text{ a digit, }u\text{ a string}),
\end{equation}
where $g_{1+b}^{\,a}$ means that $g_{1+b}$ is applied $a$ times. By induction on the length, $g_a$ is a bijection on the strings of each
length, and the first $k$ digits of $g_a(s)$ depend only on the first $k$ digits of $s$.

\begin{lemma}\label{lem:cross}
Let $q$ and $q+1$ be inner cuts of $W^{(i)}$ with the letter $a$ between them. If $q$ has the phase $s$, then $q+1$ has the phase $g_a(s)$.
Likewise $v(n+1)=g_a(v(n))$ for the cuts of $K$, with $a=K_n$.
\end{lemma}
\begin{proof}
Use induction on $i$. Let $s=bu$. The run that starts at $\dn(q)$ has $a$ letters $1+b$, and $\dn(q+1)=\dn(q)+a$ is the start of the next run. So
the first digit changes. The phase of $\dn(q+1)$ arises from the phase $u$ of $\dn(q)$ by crossing $a$ letters $1+b$. This
is~\eqref{eq:g}. For $K$ the same argument gives the first $k$ digits by induction on $k$, with $P$ in place of $\dn$.
\end{proof}

\subsection{Three moves}
From an inner cut $q$ of $W'$ we may move to each of the three cuts in~\eqref{eq:inner}. Let $q$ have the phase $bu$. The
letter after $\dn(q)$ is $1+b$ and the letter before it is $2-b$, since there a run ends. So by Lemma~\ref{lem:cross} the cuts $\dn(q)$, $\dn(q)+1$ and
$\dn(q)-1$ have the phases
\begin{equation}\label{eq:moves}
  \sm(bu)=u,\qquad \rr(bu)=g_{1+b}(u),\qquad \el(bu)=g_{2-b}^{-1}(u).
\end{equation}
Each move removes one digit. The first $k-1$ digits of the result depend only on the move and on the first $k$ digits before it. By~\eqref{eq:inner} all three
moves are always possible.

\subsection{Factors of \texorpdfstring{$K$}{K} are smooth}
Let $z$ be the two-sided sequence with $K_1K_2K_3\ldots$ to the right of a cut and $K_0K_1K_2\ldots$, read from right to left, to the
left of it. The letters next to the cut are $1$ and $2$, so a run starts there. The sequence $K_1K_2\ldots$ has the run
lengths $K_1K_2\ldots$, and $K_0K_1\ldots$ has the run lengths $K_0K_1\ldots$. So $\Delta z=z$, up to the choice of the origin, and
$z\in X$. Reading from the last letter on the left side to the right, one finds $K$. So every factor of $K$ is smooth.

\section{Where \texorpdfstring{$K$}{K} begins again}\label{sec:dict}

Put $H_0=2$ and $H_{j+1}=P(H_j)+1$. These numbers are
\[
  2,4,7,11,18,28,43,65,99,150,226,340,511,768,1153,1728,\ldots;
\]
so $H_{14}=1153$. We write $\one^D$ and $\zero^D$ for strings of $D$ ones and $D$ zeros.

\begin{lemma}\label{lem:ones}
Let $W$ be a smooth word and $D\ge1$. Suppose that an inner cut $q$ of $W^{(D)}$ has the phase $\one^D$. Then the first $H_{D-1}$ letters of
$K$ occur in $W$, starting one letter before the cut $\dn^D(q)$.
\end{lemma}
\begin{proof}
For $D=1$ the digit says that a run of letters $2$ starts at $\dn(q)$. So the letters next to this cut are $\w{12}$.

Let $D\ge2$ and $q_1=\dn^{D-1}(q)$, an inner cut of $W'$. With respect to $W'$ the cut $q$ has the phase $\one^{D-1}$. By induction $K_0\cdots K_{H-1}$ with
$H=H_{D-2}$ stands in $W'$ and starts one letter before $q_1$. The last digit of the phase is $1$, so the run of $W$ that starts at $\dn(q_1)$ consists of letters $2$. The run
before it has length $K_0=1$ and consists of a letter $1$. So from this letter on, $W$ has runs of lengths
$K_0,K_1,\ldots,K_{H-1}$ with the letters $1,2,1,\ldots$, just as $K$ has. These are $P(H)$ letters. After them at least one more letter
follows in $W$, since the last run of $W$ is not counted in $W'$. It is the first letter of the next run, and so agrees with $K$ too. So the first $P(H)+1=H_{D-1}$ letters of $K$ stand there.
\end{proof}

In $K$ we need more: all places where a beginning occurs.

\begin{proposition}\label{prop:dict}
Let $D\ge1$, $H_{D-1}<n\le H_D$ and $a\ge1$. The first $n$ letters of $K$ occur in $K$ at the cut $a$ if and only if $a=P^D(m)-1$ for some $m$ in
\[
  M_D=\{\,m>1:\ K_m=2,\ \text{and }v(m)\text{ starts with }\one^D\,\}.
\]
So $R(n)=P^D(\min M_D)-1$, and $R(n)=\infty$ if $M_D$ is empty.
\end{proposition}
\begin{proof}
\emph{$D=1$.} Here $n$ is $3$ or $4$. If $\w{122}$ occurs at $a$, then a run of two letters $2$ starts at the cut $a+1$. So $a+1=P(m)$
with $m$ odd and $K_m=2$. Conversely, such an $m$ gives $\w{1221}$ at the cut $P(m)-1$. And $a=0$ belongs to $m=1$.

\emph{$D\ge2$.} Now $n\ge5$. Let $G$ be the least number with $P(G)+1\ge n$. We show:
\begin{equation}\label{eq:step}
\begin{array}{c}
  K_0\cdots K_{n-1}\text{ occurs at }a\ge1\text{ if and only if }a=P(p)\text{ for an even }p\ge1\\
  \text{at which }K_0\cdots K_{G-1}\text{ occurs.}
\end{array}
\end{equation}

Let $p$ be even and let $K_0\cdots K_{G-1}$ occur at $p$. Run $p$ consists of letters $1$, as run $0$ does. So from the cut $P(p)$ on we
read runs with the lengths and letters of the first $G$ runs of $K$, and then the first letter of the next run, which is also as in $K$. These are
$P(G)+1\ge n$ letters.

Conversely, let $K_0\cdots K_{n-1}$ occur at $a\ge1$. It starts with $\w{12211}$. If $K_{a-1}=1$, then $\w{112211}$ would stand at $a-1$. As there is
no $\w{111}$ and no $\w{222}$, these would be three complete runs of length $2$, and $\w{222}$ would occur in $K$. So $K_{a-1}=2$, and a run of
letters $1$ starts at $a$. So $a=P(p)$ with $p$ even, and $p\ge1$ as $a\ge1$. By the choice of $G$ we have $P(G-1)+2\le n$. So the copy at $a$ contains copies of the runs $0,\ldots,G-2$ of $K$, each followed by a further letter, and then
two more letters, at the places of $K_{P(G-1)}$ and $K_{P(G-1)+1}$. These two are equal if and only if the run that starts there has length $2$. So the runs $p,\ldots,p+G-1$
have the lengths $K_0,\ldots,K_{G-1}$. This proves~\eqref{eq:step}.

From $P(H_{D-2})+1=H_{D-1}<n\le H_D=P(H_{D-1})+1$ we get $H_{D-2}<G\le H_{D-1}$. So by induction the numbers $p\ge1$ at which $K_0\cdots K_{G-1}$ occurs are the
numbers $P^{D-1}(m)-1$ with $m\in M_{D-1}$. Such a $p$ is even if and only if $P^{D-1}(m)$ is odd, that is, if the $D$-th digit of $v(m)$ is $1$ as well, so
that $m\in M_D$. And as $K_p=1$, we have $P(p)=P(p+1)-1=P^D(m)-1$.

The last statement follows since $P$ is increasing.
\end{proof}

For example $M_1=\{5,7,11,\ldots\}$ and $K$ starts with $\w{1221121}$. The first four letters occur again at the cut $P(5)-1=6$.

\section{Fifteen ones can be forced}\label{sec:forced}

\subsection{The finite computation}
We say that a string $s$ of digits \emph{leads in $k$ steps} to a string $t$ if some $k$ moves~\eqref{eq:moves} turn $s$ into a string that starts with~$t$.

\begin{lemma}[computer-assisted]\label{lem:transfer}
For each row of the following table, every string that starts with $\one^p$ and has at least $p+f$ digits leads in the given
number of steps to $\one^{p'}$.
\[
\begin{array}{c@{\qquad}rrrr}
  & p & f & \text{steps} & p'\\ \hline
  \textup{(T1)} & 0 & 31 & 22 & 9\\
  \textup{(T2)} & 9 & 27 & 25 & 11\\
  \textup{(T3)} & 11 & 27 & 26 & 12\\
  \textup{(T4)} & 12 & 29 & 28 & 13\\
  \textup{(T5)} & 13 & 30 & 29 & 14\\
  \textup{(T6)} & 14 & 31 & 30 & 15
\end{array}
\]
\textup{(T1)}, \textup{(T2)} and \textup{(T3)} need only the moves $\sm$ and $\rr$.
\end{lemma}

In each row, steps $=p+f-p'$. So the claim concerns exactly the $2^f$ strings of $p+f$ digits that start with $\one^p$; further digits do not matter.

\begin{proof}[Proof by computation]
Fix a row. Let $E_{p'}$ be the set of all strings of $p'$ digits except $\one^{p'}$, and for $l\ge p'$ let
\[
  E_{l+1}=\{\,s\text{ of }l+1\text{ digits}:\ \sm(s),\rr(s),\el(s)\in E_l\,\}.
\]
For (T1) to (T3) leave out $\el$. By induction $E_l$ is the set of the strings of $l$ digits that do not lead to $\one^{p'}$ in $l-p'$ steps. We have
to show that no string in $E_{p+f}$ starts with $\one^p$.

For (T1) two programs compute the sets $E_l$ up to $l=31$, one as tables of bits and the other as lists. The last sizes, for $l=28,\ldots,31$, are $78007$, $3995$, $49$, $0$.

The other rows are too long for tables of all strings. There one uses the known digits $\one^p$ for the first $d=p+f-l$ steps, where
$l$ is the largest length for which a table is made, and $1\le d\le p$. This is done as follows. Every string of digits is the phase of an inner cut of some smooth word, since a smooth word can be
expanded with any prescribed first letters. Let $q$ be such a cut with the phase $\one^du$, where $u$ has $l$ digits. Let $B_d$ be the word that consists of
$K_0K_1\cdots$, written from right to left up to a certain length, and then of $K_1K_2\cdots$ up to a certain length, where the two lengths $\lambda_d$ and $\varrho_d$ are given by
\begin{equation}\label{eq:lengths}
  \lambda_1=\varrho_1=1,\qquad \lambda_{j+1}=P(\lambda_j)+1,\qquad \varrho_{j+1}=P(\varrho_j+1).
\end{equation}

\emph{Claim. The word $B_d$ stands around the cut $\dn^d(q)$, with $\lambda_d$ letters to the left of it, and every cut of this copy, both ends included, is reached from $q$ by $d$ moves.}

For $d=1$ we have $B_1=\w{12}$, and the three cuts are those of the three moves. Suppose that the claim holds after $j$ steps. Consider the images $\dn(c)$ of the cuts $c$ of the
copy of $B_j$. Neighbouring images have distance $1$ or $2$. So the moves to $\dn(c)$ and $\dn(c)+1$ reach every cut from the first image to one place beyond the last, and the move to $\dn(c)-1$ from the first cut reaches one
place before the first image. The word between these ends consists, to the right of the central cut, of runs with the lengths $K_1,\ldots,K_{\varrho_j}$ and letters $2,1,\ldots$,
and one letter of the next run; to the left, of runs with the lengths $K_0,\ldots,K_{\lambda_j-1}$ and letters $1,2,\ldots$, and one letter of the next run. As in the proof of Lemma~\ref{lem:ones} this is
$B_{j+1}$. This proves the claim. With only two moves the same holds for the part of $B_d$ to the right of the central cut.

The central cut has the phase $u$. By Lemma~\ref{lem:cross} the phases of the other cuts of $B_d$ arise from $u$ by crossing the letters of $B_d$ one by one. If
$\one^du\in E_{p+f}$, all these phases are in $E_l$. The programs compute the table $E_l$ and go through all $2^f$ strings $u$ that start with $\one^{p-d}$. For each
of them they find a cut of $B_d$ whose phase is not in $E_l$. So $E_{p+f}$ contains no string that starts with $\one^p$.
\end{proof}

Section~\ref{sec:programs} says which programs do this, and what has been done twice.

\subsection{Proof of Theorem~\ref{thm:forced}}
Let $W$ be a smooth word with $|W|\ge10^{40}$. If $W^{(175)}$ had at most one letter, then Lemma~\ref{lem:length}, used $175$ times, would
give
\[
  |W|+7\le8\cdot(5/3)^{175}<5.4\cdot10^{39},
\]
a contradiction. So $W^{(175)}$ has an inner cut. Its phase has $175$ digits. Use the six rows of Lemma~\ref{lem:transfer} one after
the other. They take $22+25+26+28+29+30=160$ steps. The numbers of digits before the six parts are
\[
  175,\ 153,\ 128,\ 102,\ 74,\ 45,
\]
and the parts need $31$, $36$, $38$, $41$, $43$ and $45$ digits. So each part can be made. At the end we have an inner cut of $W^{(15)}$ whose phase is $\one^{15}$. By Lemma~\ref{lem:ones} the first
$H_{14}=1153$ letters of $K$ occur in $W$.\qed

\subsection{Proof of Proposition~\ref{prop:minimal}}
If $X$ is minimal, every smooth word occurs in every $x\in X$, and the beginnings of $K$ are smooth. Conversely, suppose that they occur in
every $x\in X$. A \emph{minimal subsystem} is a minimal nonempty closed shift-invariant subset of $X$. Each one contains all two-sided sequences whose factors all occur in $K$, and such sequences exist by compactness. Different
minimal subsystems are disjoint. So there is only one, $N$ say. Taking run lengths maps minimal subsystems to
minimal subsystems \cite[Proposition~2.4]{MWW2}, so $\Delta^kN=N$ for all $k$, and $N$ is the only minimal subsystem with this property. By \cite[Proposition~2.8]{MWW2} the union of all minimal subsystems $N'$
with $\Delta^kN'=N$ converges to $X$ as $k\to\infty$. This union is $N$ for every $k$. So $N=X$. Another proof, which does not use \cite{MWW2}, is in our note~\cite{PC}.\qed

\section{Long rows of ones come late}\label{sec:late}

\subsection{The scan}
Let $J(b)$ be the number of zeros at the start of $v(b)$.

\begin{lemma}[computer-assisted]\label{lem:scan}
\begin{itemize}
\item[\textup{(S1)}] The least element of $M_{26}$ is $675{,}612{,}269$.
\item[\textup{(S2)}] $J(b)<36$ for $1\le b\le99{,}012{,}092{,}369$, except that $J(79{,}161{,}021{,}730)=40$. The letters of $K$ after this cut are $1,2$. The next cut, $99{,}012{,}092{,}370$, has $J\ge40$.
\item[\textup{(S3)}] $P^{48}(2)=556{,}582{,}010$ and $P^{60}(2)=72{,}214{,}051{,}912$. Moreover
\[
\begin{array}{lll}
 H_{25}=99{,}667,& H_{26}=149{,}531,& P^{28}(2)=167{,}388,\\
 H_{36}=8{,}622{,}646,& H_{37}=12{,}933{,}971,& P^{39}(2)=14{,}478{,}573 .
\end{array}
\]
\end{itemize}
\end{lemma}
\begin{proof}[Proof by computation]
The programs write down $K$ and go from cut to cut. They keep the first digits of the column, $26$ digits for (S1) (the second program for (S1) reads $20$ of them from a table) and $35$ or $34$ digits for (S2), and
change them by Lemma~\ref{lem:cross}. Longer rows of zeros are read off at later cuts: for even $b$ we have $J(b)=J(P(b))+1$. In this way the value $40$ in (S2) was found. The program also reports that the cut $79{,}161{,}021{,}732$ has the same first $40$ digits as the cut $2$. By Lemma~\ref{lem:cross} this leaves only the letters $1,2$ after the cut $79{,}161{,}021{,}730$. The numbers $P^r(2)$ and $H_j$ in (S3) are found by summation. For
$P^{60}(2)=P^{24}(P^{36}(2))$ one sums the lengths of the $24$-fold expansions of the first $P^{36}(2)$ letters; such a length depends only on
the letter and on $24$ digits of the column.
\end{proof}

Part (c) of Theorem~\ref{thm:late} is a restatement of (S2): the beginning of length $b$ is $35$-regular if and only if $J(b)\ge36$, and $\infty$-regular if and only if $J(b)=\infty$.

\begin{lemma}\label{lem:zeros}
Let $D\ge2$ and $m\in M_D$. Then $b=P(m)-1$ satisfies $b\ge1$ and $J(b)\ge D-1$.
\end{lemma}
\begin{proof}
As $m>1$, $b\ge P(2)-1=2$. The number $m$ is odd, so run $m-1$, which ends at the cut $P(m)$, consists of letters $1$. So $K_b=1$, and $v(P(m))=g_1(v(b))$. The
string $v(P(m))$ starts with $\one^{D-1}$. Now $g_1$ is a bijection on strings of $D-1$ digits, and it maps $\zero^{D-1}$ to
$\one^{D-1}$, because $v(0)=000\ldots$, $v(1)=111\ldots$ and $K_0=1$. So $v(b)$ starts with $\zero^{D-1}$.
\end{proof}

\subsection{From the scan to a bound}

\begin{lemma}\label{lem:bound}
Let $D\ge1$ and $r\ge3$ be such that $P(m)\ge P^r(2)$ for every $m\in M_D$, and put $\delta=P^{D+2}(2)-H_D$. Suppose that $\delta\ge3$. Then
$R(n)+1\ge P^{r-3}(n+\delta)$ for every $n>H_{D-1}$.
\end{lemma}
\begin{proof}
For $E\ge D$ let $\delta_E=P^{E+2}(2)-H_E$. If $\delta_E\ge3$, there is a $2$ among the letters of $K$ between the cuts $H_E$ and $P^{E+2}(2)$. So
\[
  \delta_{E+1}=P\bigl(P^{E+2}(2)\bigr)-P(H_E)-1\ \ge\ (\delta_E+1)-1=\delta_E .
\]
Hence $\delta_E\ge\delta$ for all $E\ge D$.

Let $n>H_{D-1}$, and let $E\ge D$ be the number with $H_{E-1}<n\le H_E$. If $M_E$ is empty, $R(n)=\infty$. Otherwise let $m=\min M_E$. As $M_E\subseteq M_D$, Proposition~\ref{prop:dict}
gives
\[
  R(n)+1=P^{E-1}(P(m))\ \ge\ P^{E-1+r}(2)=P^{r-3}\bigl(P^{E+2}(2)\bigr)\ \ge\ P^{r-3}(H_E+\delta)\ \ge\ P^{r-3}(n+\delta).\qedhere
\]
\end{proof}

It remains to bound the iterates of $P$ from below. As three successive letters have a sum of at least $4$, $P(t)\ge(4t-2)/3$. The next lemma is close to $3t/2$.

\begin{lemma}[computer-assisted]\label{lem:sum}
$P(t)\ge\gamma t-184$ for every $t\ge0$, where $\gamma=7499/5000=1.4998$.
\end{lemma}
\begin{proof}
Give a letter $1$ the weight $2499$ and a letter $2$ the weight $-2501$. Then $K_0\cdots K_{t-1}$ has the weight $7499t-5000P(t)$. We show that it is at
most $920{,}000=5000\cdot184$.

\emph{Tiles.} $K$ is the $23$-fold expansion of itself. The letter $K_n$ expands to the word between the cuts $P^{23}(n)$ and $P^{23}(n+1)$. This word, the
\emph{tile} of $n$, depends only on the letter $K_n$ and on the first $23$ digits of $v(n)$, which give the letters of the runs. Let $w_n$ be its weight. By Lemma~\ref{lem:cross} the digits for $n+1$ follow from those
for $n$ and from $K_n$. So one table with $2^{23}\cdot2$ entries contains all weights, and also the
largest weight of a beginning of a tile. This largest weight is $167{,}273$.

\emph{Sums of tiles.} A beginning of $K$ consists of the tiles of $0,\ldots,N-1$ and a beginning of the tile of $N$. Let $S_k=w_0+\dots+w_{k-1}$, and let $i\le N$ be the last
index at which $S_i$ is the least of $S_0,\ldots,S_N$. Then $S_i\le S_0=0$, so $S_N\le S_N-S_i$, and $S_k-S_i>0$ for $i<k\le N$. So it is enough to bound the total weight of a word
$K_i\cdots K_{N-1}$, started with any $23$ digits, all of whose nonempty beginnings have positive total weight.

\emph{The search.} The program starts from each of the $2^{23}$ strings of digits and adds letters one by one, as long as the total weight of the tiles is positive and the word passes the
following test. Take run lengths repeatedly, where a run of length $1$ at either end is left out; in no row may three equal letters follow
each other. All factors of $K$ pass the test, since the runs that are kept are complete runs of $K$. The search ends by itself: it finds
$547{,}812{,}125$ words with a starting string, the longest with $270$ letters, and the largest total weight is $752{,}253$.

So the weight of every beginning of $K$ is at most $752{,}253+167{,}273=919{,}526$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:late}]
(a) Use Lemma~\ref{lem:bound} with $D=26$ and $r=49$. By (S1) and (S3) every $m\in M_{26}$ is larger than $P^{48}(2)$, so $P(m)\ge P^{49}(2)$. Here $H_{D-1}=99{,}667$ and $\delta=167{,}388-149{,}531=17{,}857$. So
$R(n)+1\ge P^{46}(n+17{,}857)$ for $n>99{,}667$.

(b) Use it with $D=37$ and $r=60$. Let $m\in M_{37}$ and $b=P(m)-1$. By Lemma~\ref{lem:zeros}, $b\ge1$ and $J(b)\ge36$. By (S2) and (S3),
\[
  b\ge79{,}161{,}021{,}730>72{,}214{,}051{,}912=P^{60}(2).
\]
So $P(m)\ge P^{60}(2)$. Here $H_{D-1}=8{,}622{,}646$ and $\delta=14{,}478{,}573-12{,}933{,}971=1{,}544{,}602$. So
$R(n)+1\ge P^{57}(n+1{,}544{,}602)$ for $n>8{,}622{,}646$.

Now $P^i(n+\delta)\ge\gamma^in+400$ for $\delta\ge400$ and all $i\ge0$. This is clear for $i=0$. If it holds for $i$, then
Lemma~\ref{lem:sum} gives $P^{i+1}(n+\delta)\ge\gamma^{i+1}n+400\gamma-184$, and $400\gamma-184>400$. Hence $R(n)\ge\gamma^{46}n+399$ in (a) and $R(n)\ge\gamma^{57}n+399$ in (b). Finally
\[
  \gamma^{46}=125{,}179{,}746.04\ldots,\qquad \gamma^{57}=10{,}811{,}872{,}312.04\ldots
\]
Part (c) was proved after Lemma~\ref{lem:scan}.
\end{proof}

\begin{remark}
Without Lemma~\ref{lem:sum}, the bound $P(t)\ge(4t-2)/3$ alone gives $P^i(n+2)\ge(4/3)^in+2$, and so $R(n)>(4/3)^{57}n>1.3\cdot10^7\,n$ for $n>8{,}622{,}646$.
\end{remark}

\begin{proof}[Proof of Corollary~\ref{cor:linear}]
Let $n>8{,}622{,}646$. The block $K_1\cdots K_{Ln}$ contains $K_0\cdots K_{n-1}$, at some cut $a$ with $1\le a$ and $a+n\le Ln+1$. So $R(n)\le(L-1)n+1$. By
Theorem~\ref{thm:late}(b), $R(n)\ge10{,}811{,}872{,}312\,n+1$. So $L-1\ge10{,}811{,}872{,}312$.
\end{proof}

\section{First returns that are known}\label{sec:first}

The values $R(n)$ for $n\le10{,}000$ are known from the OEIS~\cite{OEIS}. By Proposition~\ref{prop:dict} they are constant for $H_{D-1}<n\le H_D$. Some of them are
\[
\begin{array}{r@{\;}c@{\;}l@{\qquad}r}
 \multicolumn{3}{c}{n} & R(n)\\ \hline
 8&\text{to}&11 & 36\\
 227&\text{to}&340 & 80{,}981\\
 341&\text{to}&511 & 8{,}440{,}209\\
 769&\text{to}&1153 & 24{,}073{,}852\\
 3886&\text{to}&5826 & 542{,}886{,}052
\end{array}
\]
The value for $n=1153$ gives the lower bound after Theorem~\ref{thm:forced}: the block of $K$ from $K_1$ on with $24{,}073{,}852+1151=24{,}075{,}003$ letters does
not contain the first $1153$ letters of $K$. So the first $1{,}153$ letters are forced, but the first time one meets them again is after $24$ million letters.

\begin{corollary}[computer-assisted]\label{cor:again}
The first $43{,}651{,}590$ letters of $K$ occur in $K$ a second time.
\end{corollary}
\begin{proof}
Let $b=79{,}161{,}021{,}730$. By (S2), $v(b)$ starts with $\zero^{40}$, and the letters $K_b,K_{b+1}$ are $1,2$. So $v(b+1)$ starts with $g_1(\zero^{40})=\one^{40}$ by Lemma~\ref{lem:cross}, and $b+1\in M_{40}$. By Proposition~\ref{prop:dict} all beginnings of length at most $H_{40}=43{,}651{,}590$ occur again.
\end{proof}

So $10{,}811{,}872{,}312\,n<R(n)<\infty$ for $8{,}622{,}647\le n\le43{,}651{,}590$. We do not know whether $R(n)$ is finite for larger $n$.

\begin{remark}[What to expect]
Shen conjectured that every string of $D$ digits starts the columns of a share $2^{-D}$ of all cuts, in the limit~\cite[Conjecture~2.1]{Shen}. If this holds well enough for the
first cuts too, the least element of $M_D$ has the order $2^D$, and $R(n)$ for $n\approx H_D$ has the order
$2^D(3/2)^D=3^D$. As $H_D$ grows like $(3/2)^D$, one expects $R(n)$ to grow roughly like $n^{2.71}$, where $2.7095\ldots=\log3/\log(3/2)$. So all $R(n)$ should be finite, and the
linear bounds of Theorem~\ref{thm:late} should be far from the truth for large $n$. None of this is proved.
\end{remark}

\section{The computations}\label{sec:programs}

All programs are public, in the repository of Section~\ref{sec:avail}, in the folder \path{results}. There they are in the three folders \path{structure/parity-columns}, \path{structure/parity-columns-1153} and
\path{returns/prefix-returns}. They use whole numbers only. The following parts of this paper are computer-assisted: Lemmas~\ref{lem:transfer}, \ref{lem:scan} and~\ref{lem:sum}, and with them
Theorems~\ref{thm:forced} and~\ref{thm:late} and Corollaries~\ref{cor:linear} and~\ref{cor:again}. Everything else is proved by hand.

\begin{itemize}
\item \emph{\textup{(T1)}.} \path{width_walk.cpp} and \path{width_tables.cpp} in \path{parity-columns}. They share no code.
\item \emph{\textup{(T2)}, \textup{(T3)}.} \path{force_ones.cpp} in \path{parity-columns}. A second program, written by another contributor, is not public. Both rows also have a formal proof, see Section~\ref{sec:avail}.
\item \emph{\textup{(T4)}, \textup{(T5)}, \textup{(T6)}.} \path{wing.cpp} and \path{sweep.cpp} in \path{parity-columns-1153}. The first uses tables for strings of $l=30,31,31$ digits, and so $d=11,12,14$. It goes outwards from the
central cut. The second uses $d=p$ and goes from the left end of $B_d$ to the right. The two programs share the code that sets up the crossing maps on short strings and the code that writes down $B_d$. Both were run in full and found no
exception among the $2^{29}$, $2^{30}$ and $2^{31}$ strings.
\item \emph{\textup{(S1)}.} \path{anchor.cpp} and \path{cross91.cpp} in \path{prefix-returns}, two separate programs. The part that is used, $m>P^{48}(2)$ for all $m\in M_{26}$, also has a formal proof.
\item \emph{\textup{(S2)}.} \path{scan35.cpp} and \path{scan34.cpp} in \path{prefix-returns}, two separately written programs. Both were run in full. Their lists of all cuts up to
$901{,}999{,}951{,}872$ with at least $23$ zeros agree. The full output of \path{scan34.cpp} is stored there, and for \path{scan35.cpp} the output up to the cut $118{,}741{,}535{,}290$. The program \path{scan34.cpp} worked in $73$ pieces. Their starting digits came from \path{scan35.cpp} and were confirmed by joining the pieces from the cut $0$ on.
\item \emph{\textup{(S3)}.} \path{orbit.cpp} in \path{prefix-returns}.
\item \emph{Lemma~\textup{\ref{lem:sum}}.} \path{return_bound.cpp} in \path{prefix-returns}. This part also has a formal proof.
\end{itemize}

\section{Availability and use of AI}\label{sec:avail}
\emph{Availability.} This paper is a rewritten version of parts of three notes in the author's public repository
\begin{center}
\url{https://github.com/paglijoh-code/kolakoski-results}
\end{center}
Theorem~\ref{thm:late}(a) is in the first version of \path{results/returns/prefix-returns} (commit \texttt{2c63e56}, dated 18 December 2026, 01:29 UTC). The
wording of some statements there was corrected on 22 December. Parts (b) and (c) came with version~2 (commit \texttt{bd4a020}, 23 December 2026, 23:07 UTC). The
first $340$ letters of $K$, with the explicit length $256{,}869{,}295$ in place of $10^{40}$, are in \path{results/structure/parity-columns} (commit \texttt{d67c1ac}, 23 December 2026, 21:30 UTC). The
step to $1{,}153$ letters is in \path{results/structure/parity-columns-1153} (commit \texttt{8c8bd8c}, 26 December 2026, 22:04 UTC), and has not changed since. The note gives no length there; the number $10^{40}$, Lemma~\ref{lem:length} and
Corollary~\ref{cor:again} were added in this paper. Proposition~\ref{prop:dict} joins Theorems~1 and~2 of \path{prefix-returns}, with a changed proof. That note also has a dichotomy for $R(n)/n$, the initial critical exponent
of $K$, which is $16/9$, and a result on periodic columns.

\emph{Use of AI.} The results were discovered with AI research tools, directed by the author. The text of this paper
was written mainly by AI tools.

\emph{Checks.} The notes report the following. For Theorem~\ref{thm:late}(a), Theorems~1 and~2 of the note and the step from the scan to the bound were refereed blind by one independent referee, and the
computations were rerun; Lemma~\ref{lem:sum} and the constant were checked and rerun but not refereed separately. For (b) and (c) an independent reader checked the step from the scan to the bound, recomputed its numbers with a separate program and compared the stored outputs of the two
scans; the two long scans were not repeated. For Theorem~\ref{thm:forced}, the part up to twelve ones, (T1) to (T3), was read line by line by a blind referee, who reran the programs and wrote a separate one. For
(T4) to (T6) the searches were replayed by both programs, and an independent reader checked by hand the step from the recorded outputs to the $1{,}153$ letters. All these referees and readers were AI systems,
not people. The proofs in the form given here were then read by another blind AI referee, who found no gap. This referee repeated (T1) to (T4), (S1), (S3) and the search for Lemma~\ref{lem:sum} in full with separate programs, and (T5) and (T6) on samples, but not the two long scans. The stronger form of Corollary~\ref{cor:again} is due to this reading. No person has checked the proofs line by line, and there has been no peer review by a journal.

\emph{Formal proof.} The folder \path{lean} of the same repository has Lean~4 files for parts of the notes.
\begin{itemize}
\item Theorem~\ref{thm:late}(a) is covered in full: \texttt{thm4\_full} in \path{ReturnsRun/Main.lean}. This includes Proposition~\ref{prop:dict} (\texttt{thm2} in \path{KolakoskiCore/PrefixReturns.lean}), the part of (S1) that is used, and Lemma~\ref{lem:sum}.
\item Theorem~\ref{thm:late}(b) and the second sentence of (c) are covered only under a hypothesis, namely that the long scan (S2) and the value of $P^{60}(2)$
are right. See \texttt{return\_bounds} and \texttt{no\_zero\_column} in the file \path{ReturnsExtended.lean}.
\item Of Theorem~\ref{thm:forced} only the part up to twelve ones is covered, (T1) to (T3): \texttt{lemma5} in \path{ColSeeds.lean}. There is no formal proof of (T4) to (T6) or of the theorem.
\end{itemize}
The finite computations in these files are run as compiled programs, so these proofs also trust the Lean compiler. The Lean files were written with AI tools too. A clean rebuild of the whole project has not
been done yet: the files were checked in pieces, with parts of the build reused from earlier runs.

\emph{Reading.}
The author has read the abstract and the introduction, and relies on the formal proofs, where there are any, and on the computations and checks by AI systems for the rest.

The author's ORCID is \href{https://orcid.org/0009-0004-6768-9612}{0009-0004-6768-9612}.

\end{document}